\documentclass[11pt,letterpaper]{article}
\usepackage[hmargin=1in,top=.95in,bottom=.81in,headheight=16pt,headsep=17pt,footskip=29pt]{geometry}
\makeatletter
\def\ps@lemma{%
  \def\@oddhead{\vbox{\hbox to\textwidth{\normalfont\small
    \textit{Project Lemma}\enspace\PLnumber\hfil
    \@date\enspace$\cdot$\enspace Version~\PLversion}%
    \vskip4pt\hrule height .35pt}}%
  \def\@oddfoot{\normalfont\small\hfil\thepage\hfil}%
  \let\@evenhead\@oddhead\let\@evenfoot\@oddfoot}
\renewcommand{\maketitle}{%
  \par\begingroup\centering
  {\LARGE\bfseries\@title\par}\vskip10pt
  {\large\@author\par}\endgroup\vskip5pt}
\makeatother
\newcommand{\PLsubjects}[2]{\par\begingroup\small
  \noindent\textbf{Keywords}\quad #1\par
  \noindent\textbf{Mathematics Subject Classification (2020)}\quad #2\par\endgroup}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}

\theoremstyle{definition}

\theoremstyle{plain}
\newcommand{\PLreferences}{%
  \small\let\PLorigbib\thebibliography
  \renewcommand{\thebibliography}[1]{\PLorigbib{##1}%
    \setlength{\itemsep}{1pt}\setlength{\parsep}{0pt}}}
\newcommand{\PLnumber}{011}
\newcommand{\PLversion}{3.0.5}
\DeclareMathSizes{10}{10}{8}{8}
\DeclareMathSizes{10.95}{10.95}{8}{8}
\ifdefined\XeTeXversion\else
  \IfFileExists{lmodern.sty}{\usepackage[T1]{fontenc}\usepackage{lmodern}}{}
\fi
\ifdefined\XeTeXversion
\newcommand{\PLpaint}[2]{#2}
\newcommand{\PLbox}[2]{\begingroup\setbox0=\hbox{\kern\fboxsep #2\kern\fboxsep}%
\rlap{\PLpaint{#1}{\vrule width\wd0 height\ht0 depth\dp0}}\box0\endgroup}

\else
\usepackage{xcolor}
\let\PLbox\colorbox
\let\PLpaint\textcolor
\definecolor{sea}{HTML}{185B61}
\definecolor{hot}{HTML}{AA3926}
\definecolor{ice}{HTML}{F1F4F5}
\fi
\hypersetup{pdftitle={Finite Bounds for Two-Row Latin Rectangle Imbalance},pdfauthor={Troy Valiyaparampil},
  pdfsubject={A mesh certificate for two-row Latin rectangle imbalance on multiples of 48, with a lower bound on the limiting constant.},
  pdfkeywords={Latin rectangle, spatial balance, permuton, autocorrelation, MSC 05B15, 05C12}}

\title{Finite Bounds for Two-Row\\Latin Rectangle Imbalance}
\author{Troy Valiyaparampil\\{\small Independent researcher}}
\date{19 December 2026}
\newcommand{\figtitle}[2]{\par\smallskip\refstepcounter{figure}\label{#1}%
  \noindent{\normalfont\small\textbf{Figure~\thefigure.} #2\par}\medskip}
\newcommand{\PLat}[3]{\put(#1,#2){\makebox(0,0){#3}}}
\newcommand{\PLdot}[4]{\put(#1,#2){\PLpaint{#3}{\circle*{#4}}}}
\newcommand{\PLbar}[5]{\put(#1,#2){\PLpaint{#5}{\rule{#3pt}{#4pt}}}}
\begin{document}
\maketitle
\begin{abstract}
For a two-row Latin rectangle let $M_n$ be the minimum total absolute
deviation of the pairwise symbol distances from their mean. We raise the
lower bound on $\lim M_n/n^3$ from $2999/32400$ to $1047949/9600000$,
about $0.109161$. We minorize the positive distance shortfall by a
piecewise bilinear function. Some terms have expectations fixed by the
two individual rows; the others have nonnegative ordered sums by an
autocorrelation identity. Integer coefficients certify the inequality on
the entire distance square. Lean verifies the finite bound for every
positive multiple of $48$. The conclusion about the real limit uses the
convergence theorem of Li and Ganesh.
\end{abstract}
\PLsubjects{Latin rectangle, spatial balance, permuton, autocorrelation}{05B15, 05C12}

\section{The finite bound and the limit}
Each row of a two-row Latin rectangle is a permutation of the symbols
$0,\ldots,n-1$, and the entries in each column differ. Write $p_i(u)$ for
the column of symbol $u$ in row $i$. The two-row spatial imbalance
\cite{diaz,li} and its minimum are
\[
 D_{uv}=\sum_{i=1}^{2}|p_i(u)-p_i(v)|,\quad t_n=2(n+1)/3,\quad
 I(L)=\sum_{u<v}|D_{uv}-t_n|,\quad M_n=\min_L I(L).
\]
There are $n-d$ unordered pairs at distance $d$ in each row, so $t_n$ is
the mean of $D_{uv}$ on distinct pairs.

\begin{theorem}\label{main}
For $q\ge1$, $n=48q$, and every two-row Latin rectangle $L$ of order $n$,
\[
 \frac{I(L)}{n^3}+\frac{2(n+1)}{3n^2}\ \ge\ B,\qquad
 B=\frac{1047949}{9600000}.
\]
\end{theorem}
\section*{Related work}
Problem 010 gives the asymptotic lower bound \(1/12\)
for each fixed row count \cite{prior}. For two rows it suffices to
use orders \(48q\). Li and Ganesh prove convergence of
$M_n/n^3$ and identify its limit with a minimum over permutons
\cite[Proposition~10]{li}. Together with the construction of
version~2 \cite{second}, Theorem~\ref{main} gives
\[
 \boxed{\displaystyle
  0.10916135\ldots=\frac{1047949}{9600000}\ \le\
  \lim_{n\to\infty}\frac{M_n}{n^3}\ \le\
  \frac{256}{2187}=0.11705532\ldots .}
\]
The previous lower bound was \(2999/32400\) \cite{second}.
The new bound exceeds \(5/48\) by \(15983/3200000\).

\paragraph{The mesh and a pair on its boundary.}
For the normalized gap sum \(D_{uv}/n\), the shortfall below \(2/3\) changes slope at \(32/48\).
With \(48\) subdivisions the threshold passes through grid vertices,
and each mesh interval spans exactly \(q\) rank steps when \(n=48q\).
For example, take \(n=96\), \(p_1(u)=u\) and \(p_2(u)=u+1\bmod96\),
then exchange the second-row positions of symbols \(31\) and \(33\).
Symbols \(0,31\) now have gaps \(31,33\), whose sum is exactly \(2n/3\).

\newpage
\section{A minorant of the physical shortfall}
Write $z_+=\max(z,0)$ and $K(a,b)=(2/3-a-b)_+$.
Draw two symbols $u,v$ independently and uniformly, allowing equality.
Put $a=|p_1(u)-p_1(v)|/n$ and $b=|p_2(u)-p_2(v)|/n$. The ordered sum
of $(t_n-D_{uv})_+$ off the diagonal equals $I(L)$: on unordered pairs
the total signed deviation vanishes, and ordering doubles the deficit.
Adding the $n$ diagonal terms gives
\[
 \mathbb E K(a,b)\le \frac{I(L)+nt_n}{n^3}.
\]
It suffices to bound the expectation from below. Both ranks of each
sampled symbol come from the same rectangle.

Let $m=48$, $P=2m$, $h=3$, $D=100000$. Wave $k$ is a list of $P$
integers $w_{kr}$, extended periodically in $r$. At a knot $d/m$ define
\[
 f_k(d/m)=\frac{1}{Ph^2}\sum_{r=0}^{P-1}w_{kr}w_{k,r+d}.
\]
Interpolate linearly between knots. The functions are even under periodic
extension to the real line with period $2$. For a second list of integers
$v_i$, define $F(i/m)=v_i/D$ and interpolate in the same way.
The certificate contains ten waves and 22 triples $(k,l,c)$ with $c\ge0$.
Its minorant is
\[
 H(a,b)=F(a)+F(b)+
 \sum_{(k,l,c)}\frac{c}{2D}\bigl(f_k(a)f_l(b)+f_l(a)f_k(b)\bigr).
\]
Positive-definite auxiliary functions occur in classical energy bounds
\cite{cohnkumar}. Here the two univariate potential terms exploit the
prescribed rank marginals.

\paragraph{Full-square check.}
On each mesh cell $H$ is bilinear. Where $K$ is affine, the four corner
inequalities imply $H\le K$ by bilinear interpolation. The other cells
have lower-left corner $(i/m,j/m)$ with $i+j=31$. Write a point in such
a cell as $(a,b)=((i+s)/m,(j+t)/m)$, with $0\le s,t\le1$. Then
$K(a,b)=(1-s-t)_+/m$, and the threshold is $t=1-s$
(Figure~\ref{fig:threshold}). Here $H_{00},H_{01},H_{10},H_{11}$ denote
the values at the four local corners. Corner tests alone can miss an
interior violation because $K$ changes slope across the threshold.
At the two threshold corners $H_{01},H_{10}\le0$. The certificate also
verifies $H_{00}+H_{11}\le0$ in each cut cell. On the threshold diagonal,
$H$ has value
\[
 (1-s)^2H_{01}+s^2H_{10}+s(1-s)(H_{00}+H_{11})\le0
       \qquad(0\le s\le1).
\]
For each $s\in[0,1]$, the difference $K-H$ is affine on the vertical
segments $0\le t\le1-s$ and $1-s\le t\le1$. It is nonnegative at the
bottom and top by interpolation along the cell edges, and at the join
by the diagonal bound. The integer check covers \(49^2\) knots and all \(32\) cut cells.

\enlargethispage{\baselineskip}
\begin{figure}[!htb]
\centering\small
\setlength{\unitlength}{1pt}
\begin{picture}(445,88)
\put(45,12){\framebox(62,62){}}
\PLpaint{hot}{\linethickness{1.3pt}\qbezier(45,74)(76,43)(107,12)}
\multiput(76,12)(0,5){13}{\PLbar{0}{0}{.8}{2}{sea}}
\PLdot{76}{43}{sea}{5}
\PLat{28}{12}{\(H_{00}\)}\PLat{28}{74}{\(H_{01}\)}
\PLat{124}{12}{\(H_{10}\)}\PLat{124}{74}{\(H_{11}\)}
\PLat{61}{26}{\scriptsize \(K>0\)}\PLat{91}{63}{\scriptsize \(K=0\)}
\PLat{76}{3}{\((s,0)\)}\PLat{76}{83}{\((s,1)\)}
\PLbar{81}{43}{33}{.55}{sea}\PLat{140}{43}{\((s,1-s)\)}
\PLat{308}{77}{\textbf{The pair \(0,31\) at \(n=96\)}}
\PLat{308}{58}{\(48(a,b)=(15+\tfrac12,16+\tfrac12)\)}
\PLat{308}{38}{\PLpaint{sea}{\(s=t=1/2,\qquad K=0\)}}
\PLat{308}{15}{\(\displaystyle\frac{(1-s)(1-t)}{48}=\frac{1}{192}>0\)}
\end{picture}
\figtitle{fig:threshold}{The vertical line crosses the threshold at the midpoint.
The product on the right agrees with \(K\) at all four corners but exceeds it at the midpoint.}
\end{figure}

\newpage
\section{Why the products have nonnegative average}
On the cyclic group of length $Pq$ replace each wave entry $w_{kr}/h$
by $q$ identical consecutive entries; call the resulting function $W_k$.
A shift of $d=iq+r$, $0\le r<q$, overlaps offsets $i$ and $i+1$ on
respectively $q-r$ and $r$ slots of each block. Thus the normalized
autocorrelation of $W_k$ at $d$ equals $f_k(d/n)$. The correlation is even,
so signed rank differences can be used throughout.
For the gap \(31=15\cdot2+1\) in Figure~\ref{fig:threshold}, each block
splits evenly between offsets \(15\) and \(16\). For the first wave
the correlations \(41/144\) and \(221/864\) average to \(467/1728\).

Write $E_s$ and $E_t$ for uniform means over independent cyclic shifts.
Expanding a square and translating the shifts gives
\[
 \mathbb E_{u,v}\, f_k(a)f_l(b)
   = E_s E_t
     \left(\frac1n\sum_u W_k(s+p_1(u))W_l(t+p_2(u))\right)^2
   \ge0 .
\]
The factorization uses independent draws of the two \emph{symbols}.
The two positions belonging to a single symbol may be dependent. The
same reasoning applies with $k,l$ interchanged, so $\mathbb E H(a,b)$
is at least $\mathbb E(F(a)+F(b))$.

\paragraph{Averaging the potential.}
For any row, each ordered distance $d>0$ has multiplicity $2(n-d)$,
and the diagonal has multiplicity $n$. Put $V_i=v_i/D$. Substituting
the interpolation rule for $F$, and summing first over the residues
$0\le r<q$ in $d=iq+r$, gives
\begin{align*}
 \mathbb E F(a)&=J+\frac{V_0-V_m}{3n^2},\\
 J&=\frac1{m^2}\sum_{i=0}^{m-1}
 \left[\left(m-i-\tfrac13\right)V_i+
       \left(m-i-\tfrac23\right)V_{i+1}\right].
\end{align*}
Indeed, start with $2\sum_{d=0}^{n-1}(n-d)F(d/n)-nV_0$ before division
by $n^2$. The terms of order $q^2$ give $n^2J$. The terms of order $q$
telescope to $nV_0$ and the constant terms sum to $(V_0-V_m)/3$.
Equivalently $J=\int_0^1 2(1-a)F(a)\,da$, the triangular rank-distance
average. The second row has the same distance multiplicities.

The certificate has $v_0=16746$ and $v_m=-17070$. Its endpoint correction
is positive, and exact evaluation gives $2J=B$. Combining the preceding
inequalities yields $B\le\mathbb E H\le\mathbb E K\le
I(L)/n^3+2(n+1)/(3n^2)$, proving Theorem~\ref{main}.

\section*{Concluding remarks}
Together the corner and diagonal tests control the entire square,
including the midpoint
where the simple product in Figure~\ref{fig:threshold} fails. The
averaging argument needs only the separate row marginals for \(F\).
Determining the exact limit and describing a minimizing permuton
remain open here.

\newpage

\section*{Verification}

The data file \texttt{dual-48-10-3.json} is in the
\texttt{certificate/} directory of the \href{https://github.com/troytsv/project-lemma/tree/two-row-latin-imbalance-v3.0.5/problems/011-two-row-latin-imbalance}{tagged source}.
The same directory contains the separate evaluator \texttt{check.py}
and its tests in \texttt{controls.py}. Numerical linear programming was used to find the coefficients.
The evaluator recomputes every integer correlation and checks the
vertex and threshold-diagonal inequalities. Controls alter weights and
potential entries, and exhibit a bilinear function that passes the corner
tests while exceeding the shortfall inside a cut cell.

Lean checks the physical rectangle model, the exact finite bound and its
rational-tolerance consequence on the orders $48q$. The release retains
the earlier all-order upper bounds. The real-limit corollary uses the
convergence statement of Li and Ganesh's Proposition~10.
\par\smallskip\noindent{\ttfamily\footnotesize
\def\tagaddress{https://github.com/troytsv/project-lemma/releases/tag/two-row-latin-imbalance-v3.0.5}%
\href{\tagaddress}{\tagaddress}\par}

\paragraph{Contributions.} Troy Valiyaparampil directed the investigation. AI systems in OpenAI Codex developed the arguments, performed the computations, wrote the Lean proofs and drafted the paper. GPT-6.2 Sol checked coefficients and normalizations and formalized the cyclic correlations and rank averages.

\raggedright
\PLreferences
\bibliographystyle{plain}
\bibliography{references}
\end{document}